\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[left=27mm,right=27mm,top=26mm,bottom=26mm,headheight=17pt,headsep=12pt,footskip=27pt]{geometry}
\usepackage{xcolor,microtype,graphicx}
\definecolor{navy}{HTML}{16334C}
\definecolor{teal}{HTML}{00695F}
\definecolor{steel}{HTML}{4B6473}
\definecolor{line}{HTML}{B5C9CA}
\usepackage[unicode,colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal,bookmarksnumbered=true,pdfdisplaydoctitle=true]{hyperref}
\hypersetup{pdftitle={Relative independence of Erd\H{o}s problem 1175 in Lean 4},pdfauthor={justin},pdfsubject={Relative consistency over ZFC}}
\makeatletter
\def\ps@article{%
\def\@oddhead{\vbox{\hbox to\textwidth{\sffamily\footnotesize\bfseries\color{teal}ERD\H{O}S 1175\hfil\normalfont\sffamily\footnotesize\color{steel}\rightmark}\vskip5pt\hbox to\textwidth{\color{teal}\rule{23mm}{.9pt}\color{line}\leaders\hrule height .45pt\hfill}}}%
\def\@oddfoot{\hfil\sffamily\small\color{steel}\thepage\hfil}%
\let\@evenhead\@oddhead\let\@evenfoot\@oddfoot
\def\sectionmark##1{\markright{RELATIVE CONSISTENCY\quad / \quad \thesection}}\def\subsectionmark##1{}}
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-3ex plus -.4ex minus -.2ex}{1.3ex}{\color{navy}\normalfont\Large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-2.3ex plus -.3ex minus -.2ex}{.85ex}{\color{navy}\normalfont\large\bfseries}}
\makeatother
\newtheoremstyle{formal}{7pt}{6pt}{\itshape}{}{\bfseries\color{navy}}{.}{.55em}{}
\theoremstyle{formal}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}

\theoremstyle{definition}

\newcommand{\Z}{\mathsf{ZFC}}
\newcommand{\CH}{\mathsf{CH}}
\newcommand{\GCH}{\mathsf{GCH}}
\newcommand{\Q}{\mathcal{Q}}
\newcommand{\A}{\aleph_1}
\newcommand{\N}{\aleph_0}
\newcommand{\Pow}{\mathcal{P}}
\newcommand{\forces}{\Vdash}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\dom}{\operatorname{dom}}

\newcommand{\txt}[1]{\texttt{\footnotesize #1}}
\newcommand{\repo}{https://github.com/zdoorr/erdos-1175-lean}
\newcommand{\rev}{ebc611d96117c35ccde95f188522938b62122220}
\newcommand{\src}[2]{\href{\repo/blob/\rev/Erdos1175Rel/#1.lean}{\txt{#2}}}
\newcommand{\code}[1]{\href{\repo/blob/\rev/Erdos1175Rel/#1.lean}{\txt{#1}}}
\newcommand{\trace}[1]{\par\nobreak\smallskip\noindent{\raggedright\color{steel}\footnotesize\sffamily\textbf{Lean}\quad #1\par}\smallskip}
\newcommand{\lead}[1]{\par\smallskip\noindent{\color{navy}\bfseries #1.}\enspace}

\newcommand{\res}{\mathbin{\upharpoonright}}

\newcommand{\Lev}{\operatorname{lev}}

\newcommand{\con}{\operatorname{Con}}

\newcommand{\hf}[2]{\href{\repo/blob/\rev/#1}{\txt{#2}}}
\newcommand{\extsrc}[2]{\href{\repo/blob/\rev/Erdos1175/Relative/#1.lean}{\txt{#2}}}

\newcommand{\leadline}[1]{\par\noindent{\color{teal}\sffamily\bfseries #1}\par}

\newcommand{\pr}{\operatorname{Pr}}

\begin{document}
\thispagestyle{empty}
\pdfbookmark[1]{Title and abstract}{title}
\noindent{\sffamily\footnotesize\bfseries\color{teal}ERD\H{O}S 1175\enspace / \enspace FORMAL PROOF SUPPLEMENT\hfill 3 JANUARY 2027}\par
\noindent{\color{teal}\rule{\textwidth}{.8pt}}\par\vspace{3mm}
{\raggedright\color{navy}\fontsize{22}{26}\selectfont\bfseries
Relative independence of Erd\H{o}s\\
problem 1175 in Lean 4\par}
\vspace{2mm}
\noindent{\small\color{steel}justin \quad$\cdot$\quad \href{\repo/tree/\rev}{Formalization and verification files}\quad$\cdot$\quad Companion to \href{https://hexagonmath.org/2701.01534v1}{2701.01534v1}}\par
\vspace{3mm}
\leadline{Abstract}
\noindent We prove in Lean that syntactic consistency of ZFC suffices for independence of the Erd\H{o}s--Hajnal question about triangle-free subgraphs of prescribed chromatic number, even over ZFC with CH. In a single countermodel with GCH, every cardinal $\mu>\A$ supports a triangle-free graph of size and chromatic number $\mu$ with no subgraph of chromatic number $\A$. The constructions start with countable models that can be externally ill-founded. The product uses two internal thinnings. At singular limits of the iteration, disjoint locations recover a starting cell without recording a path length.

\section{The theorem}
For an uncountable cardinal $\kappa$, the witness $\mu$ must work for every host, without a bound on its number of vertices. Write
\[
 \Q:\quad
 \forall\kappa>\N\ \exists\mu\ \forall G\
 \bigl(\chi(G)=\mu\ \Longrightarrow\
 \exists H\subseteq G\ (K_3\not\hookrightarrow H\ \land\ \chi(H)=\kappa)\bigr).
\]
Graphs are simple, and the forbidden embedding need not be induced. Subgraphs may omit edges as well as vertices. The Lean development fixes one closed sentence $Q$ coding $\Q$~\cite{bud,fc}.

\begin{theorem}\label{main}
If $\con(\Z)$ holds, then $\con(\Z+Q)$ and $\con(\Z+\neg Q)$ hold. In particular, $\Z\nvdash Q$ and $\Z\nvdash\neg Q$ under this hypothesis. Each extension is equiconsistent with $\Z$.
\end{theorem}

\begin{center}
\includegraphics[width=.985\linewidth]{figures/relative-map.pdf}
\end{center}

\noindent The linked Lean development is part of the proof. Sections~\ref{foundation}--\ref{schemes} describe the common semantics. Sections~\ref{pos}--\ref{collision} treat the product and Sections~\ref{neg}--\ref{endmatch} the iteration. Sections~\ref{strong}--\ref{object} prove the sharper graph and continuum results, including Theorem~\ref{inside}.
\trace{\hf{Erdos1175Rel.lean}{E1175Rel.erdos\_1175}, \src{LimitMatch/ConZFC}{equiconsistency}, \hf{VerifyRelative.lean}{expanded statement}.}

\clearpage
\section{What the premise supplies}\label{foundation}

\lead{One calculus} The language has equality and membership. Formulas are finite expressions with variables indexed by natural numbers. We use the Hilbert derivations and the ZFC axiom set of \emph{Topology by Example}~\cite{tbe}. The theory includes all separation and collection instances, with parameters. Choice is given by the ordinal enumeration principle. For a theory $T$, our definition is
\[
 \con(T)\quad\longleftrightarrow\quad
 \neg\,\exists\varphi\,
     (\pr_T(\varphi)\land\pr_T(\neg\varphi)).
\]
The same predicate $\pr$ occurs in the premise and in both conclusions of Theorem~\ref{main}. A proof of $Q$ in $\Z$ would still be a proof in $\Z+\neg Q$, contradicting the second consistency conclusion. The other implication is symmetric. Restricting axioms gives the reverse implications for consistency.
\trace{\code{Relative/Deduction}, \code{Relative/Reduction}, \src{LimitMatch/ConZFC}{con\_of\_add}.}

\lead{The graph language} Vertices may be relabelled by ordinals. A candidate graph is a relation on a vertex ordinal, tested only on that rectangle. A colouring is a relation assigning each vertex a nonempty list of colours. The lists at adjacent vertices are disjoint. Choosing their least elements recovers an ordinary colouring, with no change of palette. A corresponding disjointness test on the complete graph codes an injection. Exactness at $\kappa$ requires a colouring by $\kappa$ and the failure of every smaller ordinal palette. To work on a common vertex set, pad a subgraph by isolated vertices. For the uncountable target this preserves exactness.

The file \txt{GraphReading} compares the closed sentence with the cardinal-valued graph statement in the ambient universe of ZF sets. The separate lemma \txt{Q.original} interprets that same syntax in an arbitrary membership structure. In the latter case only graph and colouring codes in the structure are available. This distinction is essential even for a countable model.
\trace{\hf{Erdos1175/GraphReading.lean}{graph\_reading}, \src{Relative/Relations}{Q.original}, \code{Relative/Natural}.}

\lead{A ground for both constructions} Henkin completeness gives a nonempty countable structure $(M,E)$ for ZFC. Interpret the constructible universe inside this structure. The resulting model has a definable global well-order. We want a further property concerning uncountable regular strong limits. There are two cases.
\begin{enumerate}
\item If there is no such cardinal internally, retain the constructible model.
\item Otherwise take the first such $\delta$ in that model. Pass to the structure on the members of its $V_\delta$. The rank-segment and constructibility arguments give ZFC and $V=L$ there. An inaccessible of the segment would reflect to a smaller one in the parent, contradicting the choice of $\delta$.
\end{enumerate}
The resulting countable ground satisfies GCH and has no inaccessible cardinal internally. The argument uses the set theory library in~\cite{yes,interp}. The case distinction does not assume the existence of $\delta$. All references to a first ordinal in these steps use definability and the internal minimum principle.
\trace{\src{Relative/Henkin}{countable\_ground}, \code{Relative/Cut}, \src{Relative/ThinGround}{Jensen.normalized}.}

\clearpage
\section{Names, stages and the two schemes}\label{schemes}

A countable structure can have nonstandard integers. Choosing an object externally at each of its integers need not give an internal sequence. We use two kinds of recursion. For each fixed formula, the external recursion is on its finite syntax. A long construction within a model instead produces a set of ordered pairs there. A formula tests that each value follows the rule applied to the earlier history. Existence and agreement of histories are proved using the model's own induction. The definition of the test matters as much as its pointwise correctness.

\lead{The quotient} Write $q\le p$ for strengthening. Atomic equality and membership are regular truth values on conditions. Stages are set orders, with restriction to earlier stages and replacement of a prefix by a stronger one. This allows comparison of bounded names at a common stage. Negation says no strengthening forces the operand. An existential says that conditions giving a name and forcing the matrix are dense below the condition in question.

Externally, choose a descending sequence $(p_n)$ meeting the required countable family of dense tests. Identify two names if some $p_n$ forces their equality, and read membership the same way. Induction on formulas gives
\[
 N\models\varphi([\vec x])\quad\Longleftrightarrow\quad
             \exists n\ p_n\forces\varphi(\vec x).
\]
The existential step uses dense tests that give a particular witness on a positive decision. Only the finitely many parameters used in a formula need be enumerated.
\trace{\code{Relative/World}, \src{Relative/Generic}{Run.truth}, \code{InModel/FreeRecursion}.}

\lead{The layers} Images of stage names in $N$ are directed. Whenever a name is a member of an earlier set, a dense test identifies it with an entry from that stage. Thus layers are closed downwards, and bounded formulas agree. For each $x$, some layer containing $x$ contains every subset of $x$ in $N$. The proof reduces decisions about a bounded family of names to decisions at a prefix. The power set in that layer then works in the quotient. The other six individual axioms use downward closure and the corresponding stage axioms.
\trace{\code{Relative/Tower}, \code{Relative/UnionZFC}, \code{Relative/NoNew}.}

\lead{Unbounded formulas} Given $x$ and $\varphi$, demand, for every potential entry $a$ of $x$, a decision of
\[
             a\in x\ \land\ \exists b\,\varphi(a,b)
\]
with a witness on a positive decision. Below a refinement, thin to a ground set of tagged decisions predense for each entry. Form two names, retaining the entries with positive tags and one witness at each such tag. Predensity and substitution along forced equality give precisely the qualifying inputs and enough outputs for collection. Ignoring the dummy witness gives separation. This proves the schemes even for formulas whose quantifiers range beyond any one layer.
\trace{\src{Relative/Schemes}{Codes.select}, \src{Relative/Schemes}{Codes.zfc}.}

\clearpage
\section{A product for all positive targets}\label{pos}

We adapt the test of DotCSV~\cite{dot}. Fix an uncountable initial ordinal $\kappa$ in the final model. It is an ordinal of the ground and initial in every stage containing it, since a surviving injection would witness failure of initiality. The product is indexed by sets $V_\lambda$ at nonzero limit ranks. Choose one containing $\kappa$, then let $A$ be the next such level. In the ground put
\[
  \rho=|A|,\qquad B_j=\Pow^j(A),\qquad
  \theta=|B_1|,\quad \gamma=|B_2|,\quad
  \tau=|B_3|,\quad \mu=|B_4|.
\]
At $A$ the forcing writes a partial table on $B_4\times B_4$ with letters in $B_1$ and at most $\rho$ occupied keys. Interpret a host colour, using a fixed enumeration, as a column in $B_4$.

\lead{Why the host palette survives} The part of the condition below $A$ has at most $\rho$ possibilities. Later coordinates can absorb the descending tails of $\mu$ successive decisions. At the active coordinate we need at most $\tau$ compatibility codes. To see the count, represent keys by subsets of a set of size $\tau$. Separate the keys in a given domain using at most $\rho$ points and record this set together with the traces and their values. Two equal records agree on any key in both domains. There are at most $\tau$ records since $\tau^\rho=\tau$.

Against a proposed injection from $\mu$ to a smaller ordinal, decide one image at a time, retaining the strengthened tail. Two distinct arguments receive the same image with the same lower part and compatibility code. Their decisions amalgamate, a contradiction. Thus $\mu$ works as a cardinal at arbitrarily late stages. This choice precedes the choice of the host.
\trace{\code{Construction/ActualProduct}, \code{Construction/Palette}, \src{Construction/Host}{host\_initial}.}

\lead{The test graph} Now fix a host $G$ and a proper $\mu$-colouring $c$. Work at a stage seeing both and stabilizing relations on $V(G)\times\kappa$. For each row, decode the letter in column $c(x)$ as a triple below $\kappa$. Keep a host edge when the two triples, in one order, satisfy
\[
          (a,b,c'),\ (d,e,f),\qquad a<b<d<c'<e<f .
\]
The first coordinate colours this graph. In an oriented two-edge path the first coordinate of the third triple exceeds the last of the first triple. Hence the outer triples cannot cross. This excludes triangles.

The template itself has chromatic number $\kappa$. For a smaller palette choose a regular cut of $\kappa$ larger than the size of the palette. Apply the unbounded pigeonhole principle successively in the third, second and first coordinates. One colour occurs on this nested family of unbounded sets. Choose $a,b,d,c',e,f$ in that order to obtain a monochromatic crossing. The same argument works with nonempty lists.
\trace{\code{Construction/TestGraph}, \src{Construction/SpeckerIn}{monochrome}.}

\clearpage
\section{Two thinnings and a collision}\label{collision}

Suppose every row test has a smaller colouring. The difficulty is that both the graph and these colourings may depend on the generic table. The trials must respect decisions about the very objects they are testing.

\lead{A single vacant key} Fix a vertex $x$ and a row $i$ for which $(i,c(x))$ is vacant. For a triple, consider the colours that can occur at $x$ when its letter is inserted. Take these lists in the extension, using conditions with the distinguished key erased. They are nonempty by the decision property. The crossing lemma from Section~\ref{pos} gives crossing triples and a common colour. Take a joint refinement of the supporting conditions in the filter and erase the key once more. The resulting remainder permits either insertion, each giving that same colour. Only one insertion will be made at this key.
\trace{\code{Construction/TrialsAt}, \src{Construction/TrialResult}{collision}, \code{Construction/WitnessRows}.}

\begin{lemma}
Given more than $\theta$ indexed supports of size at most $\rho$, there is a root of size at most $\rho$ and a subfamily of size greater than $\theta$ whose supports are pairwise disjoint outside the root.
\end{lemma}
\begin{proof}
Otherwise, for each possible root take a maximal separated family, of size at most $\theta$. Start with an empty pool. At each of $\theta$ steps add the maximal families for all roots of size at most $\rho$ from the keys already present. The pool still has size at most $\theta$, since $\theta^\rho=\theta$. For an index outside the final pool, intersect its support with the old keys at each step. This is an eligible root. Maximality forces a collision outside that root, yielding a new key of its support at each step. This contradicts $\theta>\rho$.
\end{proof}
\trace{\src{Thinning/DeltaInside}{delta}, \code{Thinning/ShortSets}. See also~\cite{yu}.}

\lead{Simultaneous trials} Apply the lemma first to row decisions, unifying the lower condition and the root values and fusing the tails. Any further strengthening is compatible with all but at most $\theta$ of the retained rows. Reserve separate colours for exceptional columns. On the others apply the thinning again, now to trials for one vertex. Store two compatibility codes marking its vacant key with distinct letters. Equality of both codes prevents either trial from occupying the other's key, since its old letter would have to equal both markers.

The selected subset of $B_2$ and its table of trial data fit in $B_3$, since $\tau^\gamma=\tau$. If adjacent vertices shared a code, choose a common row avoiding both sets of exceptions. Their columns differ. Combine their remainders with the edge decision and insert opposite crossing letters at the two keys. The row colouring would identify the ends of a test edge. Thus the codes give an internal host colouring with a palette below $\mu$, a contradiction. A successful row test is still exact in the final quotient, since a new smaller colouring would be a new relation on the stabilized rectangle.
\trace{\code{Thinning/TwoMarks}, \code{Thinning/ColumnCode}, \code{Thinning/CrossEdge}, \src{Thinning/FinishRows}{solved\_rows}, \code{Thinning/NameGraph}.}

\clearpage
\section{The negative target in a single model}\label{neg}

The negation of $Q$ requires one uncountable target for which \emph{all} proposed host cardinals fail in one model. Use its $\A$. The diagonal case has a different obstruction from the one needed at larger widths~\cite{ks,land,beltran}.

\lead{At and below the target} For $\mu<\A$ take the complete graph on $\mu$. At $\mu=\A$ use sequences $s:\alpha\to\omega$ for $\alpha<\omega_1$, joining distinct injective sequences comparable by extension and leaving the rest isolated. Height colours this graph. If $c$ colours it countably, recursively define
\[
            f(\alpha)=c(f\res\alpha)\qquad(\alpha<\omega_1).
\]
At a first repetition the two relevant initial segments are injective and adjacent. Thus $f$ would inject $\omega_1$ into $\omega$.

In a triangle-free subgraph give $s$ a blank if it has no adjacent predecessor. Otherwise choose an adjacent predecessor $t$ and give $s$ the number $s(\dom t)$. Two adjacent vertices cannot both be blank. If they receive the same number, injectivity of the longer sequence forces their chosen predecessors to have the same length and hence to coincide. This makes a triangle. The subgraph is countably colourable.
\trace{\code{Construction/Blank}, \src{Construction/EqualCase}{equal\_case}.}

\lead{The local gap} For an infinite ground width $\eta\ge\A$ seek a graph $D$ on the ground ordinal $\eta^+$ with the following properties in a suitable extension.
\begin{enumerate}
\item Every map into $\eta$ identifies two ends of an edge of $D$.
\item Given $c:V(D)\to\omega_1$, there exists $f:V(D)\to\omega$ such that on every edge $xy$,
\[
                   f(x)=f(y)\quad\Longrightarrow\quad c(x)=c(y).
\]
\end{enumerate}
Thus a subgraph admitting an $\omega_1$-colouring admits a countable one. Extend its colouring arbitrarily to unused vertices, then restrict $f$. This excludes all subgraphs of chromatic number $\A$, whether or not they contain triangles.
\trace{\src{LocalClaims/InnerGap}{Gap}, \code{Construction/Successors}.}

\lead{Recovering the exact host size} Fix a final cardinal $\mu>\A$. For every $\alpha<\mu$ choose a ground cardinal $\eta$ with $\A\le\eta<\mu$ into which $\alpha$ injects. The ground successor of $\eta$ is at most $\mu$. Transport the local obstruction at a sufficiently late stage, with its graph and colouring relations stabilized as in Section~\ref{schemes}. It defeats palette $\alpha$. Inside the final model collect such witnesses and form their disjoint union. It admits $\mu$ colours, defeats each smaller palette and has no target subgraph, since the countable palettes of all the components can be reused. This also treats singular $\mu$.
\trace{\src{Construction/LocalWidth}{global}, \src{Construction/Assemble}{disjoint\_union}.}

\clearpage
\section{How a row system produces a gap}\label{rows}

Fix $\eta\ge\A$ and put $v=\eta^+$. The combinatorial input is a family of rows $z_b:b\times\eta\to\omega$, for $b<v$, and windows $W_{b,i}$ for $i<\eta$, each of size strictly less than $\eta$. For any labels $\ell_b<\eta$ and any replies $r_b:b\times\eta\to\omega_1$ we require $b<y<v$ and $i<\eta$ with
\begin{align*}
 D(b,y)&=\{x\in b\times\eta:z_b(x)=z_y(x)\},\\
 \ell_b&=\ell_y,\qquad D(b,y)\subseteq W_{b,i},\qquad
                 r_b\res D(b,y)=r_y\res D(b,y).
\end{align*}
The windows are chosen before the labels and replies. The single index $i$ must cover \emph{all} the agreements for this pair. This is the row problem of~\cite{mascort}, in the form needed for the column construction of~\cite{elc}.
\trace{\src{RowsIn/WinningIn}{Rows}, \code{Presets/PatternsIn}.}

\lead{Upper bound on the colourable parts} A condition carries a graph on an initial segment of $v$, a private proper colouring and a small family of countable columns. Each vertex $y$ has a test $T_y\subseteq y$ and a flag. A flagged vertex joins its test. An unflagged test constrains later extensions without creating edges. Write $a\to y$ for a forward edge. Require
\[
          x<y,\quad x,y\in T_z,\quad a\to y
                     \quad\Longrightarrow\quad x<a .
\]
Thus a test contains at most one new vertex having an old neighbour. Indeed if $x<y$ were two, an old neighbour of $y$ would have to exceed $x$. This bound is used to extend columns while keeping the auxiliary numerical tags bounded on each test.

A column is assigned a rule for possible $\omega_1$-values, using the graph and earlier columns. Equal column entries on an edge require a common allowed value at its ends. By scheduling names, each proposed $\omega_1$-colouring has a column whose rule respects it. Its countable values therefore separate every edge separated by that colouring.
\trace{\code{Diagrams/DrawingIn}, \code{Packets/PacketIn}, \code{Menus/ScheduleRules}.}

\lead{Lower bound on the graph} A putative $\eta$-colouring induces trials indexed by vertices. Store a proposed colour as a label and the relevant column answers as replies. For each earlier window, keep the possible answer patterns, of which there are at most $\eta$ by the power bounds. The extension argument arranges that two trials matching on one such window cannot have the same label when that window covers the agreements. The row property contradicts this. The formal construction assembles these data as a single internal history.
\trace{\code{Fans/SealFan}, \code{RowsIn/SaveWindows}, \src{RowsIn/RegisterWin}{rule\_out}, \src{RowsIn/OneGap}{one\_gap}.}

\clearpage
\section{The iteration and its induction principle}

The ground indexes the construction by its infinite initial ordinals, starting at $\omega$. A station is a set forcing with two strengthening relations. Ordinary extension preserves the graph and recorded values. Guided extension also keeps auxiliary choices needed at limits. A condition of a set-length iteration is a coherent sequence of the corresponding prefix states. Cutting at an earlier index is a projection. Replacing the cut by a stronger prefix gives an extension with the prescribed restriction.

\lead{What one station supplies} At width $d$ the station provides the local gap if $d\ge\A$, a matrix for the successor width and an auxiliary graph with operations that will be used at singular limits. It must also meet the preservation and closure requirements of the iteration. The auxiliary graph is distinct from the gap graph.

Write $s=d^+$ and $v=s^+$. The matrix has rows $M_x:v\times s\to\omega$ for $x<v$. Given labels $h_x<s$ and functions $g_x:v\times s\to s$, there are $x<y<v$ with $h_x=h_y$ such that
\[
  E_{xy}=\{c:M_x(c)=M_y(c)\}\ \subseteq x\times s,\quad
  |E_{xy}|\le d,\quad g_x\res E_{xy}=g_y\res E_{xy}.
\]
In particular the matrix controls agreements even outside the earlier row's natural domain. The construction combines the matrix order with the graph step and a preliminary order furnishing the auxiliary graph. Its demands on labels, replies and forcing names are verified together.
\trace{\src{MatchIn/CellsOver}{Strong}, \code{MergerIn/TableReward}, \src{FrontOrder/LocalStation}{station}.}

\lead{Base and successor} At $\omega$ there is no gap obligation. At a successor width $s$ the preceding matrix gives winning rows. Pad replies outside the row and view them as $s$-valued. Enumerate all subsets of $x\times s$ of size at most $d$ using $s$ places. The bound follows from $s=2^d$ and $s^d=s$. These are the windows. The agreement set supplied by the matrix lies in one of them.
\trace{\code{Adjacent/BaseCase}, \src{MatchIn/StrongRows}{to\_rows}, \code{Adjacent/NextReward}.}

\lead{Limits} At a limit width $\eta$, GCH and the absence of inaccessibles in the normalized ground give singularity. Preservation at the limit uses the small cofinality, bounds on maps and control of power sets below $\eta$. Earlier matrices are transferred through the intervening extensions. A separate matching argument, given next, yields the new rows.

All three cases enter a single inductive proof. A uniform formula tests success at an index. If a failure occurs there is an internally least failure below it. This justifies induction without assuming that the ordinals of the model are externally well-founded.
\trace{\code{ArithmeticLimit/LimitArithmetic}, \code{CarryMatrices/AtTheLimit}, \src{ScriptData/InductProgram}{Program.induct}, \code{Adjacent/OnlyLimits}.}

\clearpage
\section{Capturing answers at a singular limit}\label{capture}

Work in the extension by the prefix below a limit width $\eta$. The \emph{blocks} are the infinite cardinals $d<\eta$. Add $\eta$ as the root. Each block has an auxiliary graph $L_d$ on $d^+$. Its initial segments are countably colourable. Write $F_d(t)$ for the points $x$ with
\[
             t<x<d^+\quad\hbox{and}\quad
             (\forall y\le t)\ \neg L_d(y,x).
\]
Every such set is nonempty. We need the following simultaneous property. The quantification over offers takes place inside the extension.

\begin{lemma}[Capture]\label{captlemma}
Give bounds $g_d<d^+$ for the blocks. At each $u<\eta$ and for each vector $t$ of thresholds $t_d<d^+$, including the root, suppose a relation offers a vector $v$ with $v_\eta<\eta^+$ and $v_d\in F_d(t_d)$ whenever $u<d<\eta$ is a block. Then one can choose thresholds $t_u$, offered answers $v_u$, and points $H_d\in F_d(g_d)$ such that
\begin{align*}
       v_{u,d}&\le t_{n,d} &&(u<n<d,\ d\text{ a block or the root}),\\
       L_d(v_{u,d},H_d)& &&(u<d,\ d\text{ a block}).
\end{align*}
\end{lemma}
\noindent The offer at one block is allowed to depend on \emph{all} thresholds. Separate applications of a one-block statement would not justify this choice.
\trace{\src{CaptureIn/CaptureGoal}{Capture}, \src{CaptureIn/CaptureInside}{Segment.capture}.}

\lead{Recording answers} The auxiliary data at a condition consist of an initial diagram and marks on it. Start above the prescribed bounds with empty marks. In round $u$, use the current heights as thresholds and bound earlier root answers separately. Read the offered vector as a name. At a block $d>u$ the new point lies beyond the previous height and has no neighbour in the previous segment. The marking operation can therefore add it to the future neighbourhood while retaining the earlier marks. The construction uses the same vector name throughout the round.

\lead{Fusion} Each coordinate has a last round at which it can change. Beyond it take the fixed value. Before it, the history to be bounded is guided and has length at most the local width. Construct the lower bound over the prefix already assembled. This gives one condition even when the total run has length $\eta$. At the end put a new vertex above each diagram, joining exactly the marks. The initial reset gives eligibility over $g_d$, and retention gives every required edge. Reading the names yields the internal vectors in Lemma~\ref{captlemma}.
\trace{\code{VectorNames/SetThreshold}, \code{MarkerActions/TakeAction}, \code{FusionBound/FusedCoordinate}, \code{MarkerActions/FinishSweep}.}

\clearpage
\section{Locations for all sites, including the root}\label{layout}

At a site $d$ a cell is in $d^+\times d$. A row description specifies a cutoff $h_d<d^+$ at each block, with $h_\eta=b$ for row $b$. Its active cells there are $h_d\times d$. Each is assigned a different slot in $d\times d$. Both the slots and their locations are important.

\begin{lemma}
There are injections $L_d^*:d\times d\to d$ with disjoint ranges for all sites $d$, including $d=\eta$.
\end{lemma}
\begin{proof}
First choose a pairing injection $P$ on $\eta$ with $P[d\times d]\subseteq d$ for every site. Pair finite ordinals into $\omega$. For an infinite cardinal $c<\eta$, code the pairs with maximum in $[c,c^+)$ into that same interval. There are at most $c^+$ such pairs.

Choose distinct site indices $\sigma_d<d$ by internal induction on the upper site. At a successor use the preceding assignment for the smaller sites. At a singular upper site $\xi$, split the smaller sites into bounded groups using a cofinal sequence of length $\lambda<\xi$. For $d\le\lambda$ use an assignment up to a smaller bound. For $d>\lambda$ pair the group number with the index in that group's assignment. Both inputs are below $d$. Another binary coordinate separates the two cases. To include the upper site itself, recode earlier indices with one binary value and reserve a different value for it. The first site $\omega$ has no predecessors to assign. These cases exhaust the sites by the classification of sites in \src{SingularSetting/ActualAxis}{Segment.axis}. Now use $P(\sigma_d,P(u,v))$ for $L_d^*(u,v)$.
\end{proof}
\trace{\src{LocationCode/BoundedPair}{small\_pair}, \code{DisjointSites/DistinctTags}, \src{DisjointSites/SiteLayout}{Layout.disjoint}.}

\lead{Committing slots} A frame is a partial assignment of distinct slots at each site with nonzero first coordinate. For each block $i$ and site $d$ it spends at most $i^+$ distinct first coordinates in $[i^+,i^{++})$. During phase $i$, do not add assignments from earlier bands. At an active site $d>i^+$, one unused first coordinate in this band suffices to cover all as yet unassigned cells through a given threshold $t_d<d^+$. Their second coordinates can be assigned injectively below $d$.

In taking increasing unions the restriction on earlier bands is crucial. A given band either has already been frozen or there are at most $i^+$ contributing stages for band $i$. Each contributes at most $i^+$ first coordinates, so their union has size at most $i^+$. This preserves the frame condition. Uncommitted active cells of a row can always be assigned slots with first coordinate zero.
\trace{\code{FrameRules/ReserveFrame}, \code{FrameGrowth/GrowFrame}, \code{FrameChains/FrameLimits}, \code{RowList/RowSlots}.}

\clearpage
\section{Recovering a cell without a path length}\label{route}

A row description consists of a frame, a mark $m_i<i^{++}$ for each block $i$, the lower cutoffs and a set of at most $\eta$ addresses. Paint committed cells $2$. On the other cells use $1$ at the listed addresses and $0$ elsewhere. There are at most $\eta^+$ descriptions. Indeed a frame contains at most $\eta$ records, the address and record spaces have size at most $\eta^+$, and $(\eta^+)^\eta=\eta^+$. List every description unboundedly often below $\eta^+$, setting the root cutoff equal to the row index on each occurrence.
\trace{\code{Descriptions/RowSpec}, \code{Descriptions/BoundSpecs}, \src{RowList/InfiniteRoster}{roster}.}

For fixed row $b$, write $s_d$ for its slot assignment at $d$. Start the route of $x\in b\times\eta$ at $L_\eta^*(s_\eta(x))$. At a position $z<\eta$, put $d=\Lev(z)=\max(\N,|z|)$. If $d>\N$ and $z<h_d$, move to
\[
                       L_d^*(s_d(z,0))<d\le z .
\]
Otherwise stop. Define $\operatorname{Reach}_b(x,z)$ by requiring $z$ to belong to every internal set containing this start and closed under moves.

\begin{center}
\includegraphics[width=.97\linewidth]{figures/route.pdf}
\end{center}

\begin{lemma}[Unique origin]
For fixed $b$ and $z$ there is at most one $x$ with $\operatorname{Reach}_b(x,z)$.
\end{lemma}
\begin{proof}
Starts are injective. No start is the result of a move, by disjointness from the root range. Two moves ending at the same position have equal source sites and slots, hence equal predecessors. For each $x$, every reachable position is either its start or the result of a move from a reachable position. Indeed this alternative holds at the start and is closed under moves. Now the predicate \emph{every origin of this position is $x$} holds at the start of $x$ and is closed under moves by uniqueness of predecessors. Both inductions are applications of separation and the definition of reachability.
\end{proof}

\noindent For block $i$ take $W_{b,i}$ to consist of origins reaching some $z<i^{++}$. Its size is at most $i^{++}<\eta$. Use empty windows at unused indices. Given replies, write $R_b(z)$ for the reply at the unique origin, with an arbitrary default when none exists. The proof only uses its value at reached positions.
\trace{\src{Routes/UniqueOrigin}{Route.origin}, \code{Routes/RouteWindows}, \code{Routes/RouteAnswers}.}

\clearpage
\section{The countable entries and the opponent's data}\label{payload}

We now define the row entries. The roster in Section~\ref{route} already specifies the slot assignments, paints, cutoffs and marks. For block $i$, let $M_i$ be the earlier strong matrix whose row indices are below $i^{++}$ and whose cells lie in
\[
                    C_i=i^{++}\times i^+ .
\]
Write $m_i(b)$ for the mark of row $b$ at phase $i$. For $z<i^{++}$ define
\[
                    S_i(b,z)=M_i(m_i(b),(z,0)).
\]
These scores are natural numbers. With $d=\Lev(z)$, the signal at $z$ stores $S_d(b,z)$ and, if $d=j^+$, also $S_j(b,z)$. Use zero for a missing second field. This is why the two adjacent levels $i$ and $i^+$ both reveal the phase-$i$ score.
\trace{\code{PhaseTasks/MatrixFields}, \code{PathInk/PathPalette}, \src{PathInk/SignalMatch}{Artist.critical}.}

\lead{A recursive colour} Fix for each $z$ a countable proper colouring $c_z$ of $L_d$ through $z$. Code each finite tuple of natural numbers injectively into $\omega$. Define $P_b(z)$ to encode the signal and the following branch information, writing $h=h_d(b)$.
\[
\begin{cases}
  0, & d=\N,\\
  \langle 1,c_z(h)\rangle, & d>\N,\ z\ge h,\\
  \langle 0,\langle \text{paint at }(z,0),P_b(\text{next position})\rangle\rangle,
       & d>\N,\ z<h .
\end{cases}
\]
In the last case the next position is below $z$. Internal recursion on ordinals constructs the table. The entry $z_b(x)$ encodes the root paint of $x$ and $P_b$ at its starting position. The rows and all their windows are now fixed.
\trace{\code{PathInk/RouteInk}, \code{PathInk/ColorRecursion}, \src{LimitMatch/RootEntries}{Artist.draw}.}

\lead{What a partner must match} Only now fix arbitrary labels $\ell_b<\eta$ and replies $r_b$. At phase $i$ consider rows with $\ell_b<i^+$. Their scalar encodes
\[
               \bigl(\ell_b,(R_b(z))_{z<i}\bigr)
\]
below $i^+$, since $\omega_1\le i^+=2^i$. Their pattern on $C_i$ sends $(z,t)$ to $R_b(z)$. We want two rows with equal scalars whose patterns agree wherever their matrix rows agree. That gives all replies below $i$ and every needed reply at $i\le z<i^{++}$ with equal phase-$i$ scores. The remaining requirement is to coordinate their slots and cutoffs so that a common position with equal colours is reached in this range or below it.
\trace{\code{ReplyCode/ReplyScalar}, \src{ReplyCode/PayloadMatch}{Route.decode}.}

\clearpage
\section{A mark with a persistent partner}\label{tasks}

Fix phase $i$ and an existing frame. A row \emph{passes} the frame if at every site $d>i^+$ it contains the committed cells with paint $2$ and the prescribed slots. At a lower site its cutoff must also be eligible above the first coordinate of each such cell. Passing a larger frame implies passing a smaller one.

\lead{Tasks} For a prospective mark $\alpha<i^{++}$, a task specifies that mark, a scalar below $i^+$ and at most $i$ pattern values on $\alpha\times i^+$. A realization is a passing row with those data and label below $i^+$. For fixed $\alpha$ there are at most $i^+$ tasks, using $(i^+)^i=i^+$. Over all marks there are at most $i^{++}$.

Call a task \emph{live} at a frame if it has a realization after every allowed extension of that frame at phase $i$. Liveness persists under such extensions. If it is not live, one extension makes realization impossible forever. Process all tasks at a fixed mark, making this decision for each. At the resulting frame every task at that mark which is realized is live.
\trace{\code{RowList/PassingRows}, \code{PhaseTasks/TaskNotes}, \code{PhaseTasks/StabilizeNotes}.}

\begin{lemma}
After extending the frame there is a mark $\beta<i^{++}$ such that every passing row with mark $\beta$ and label below $i^+$ has a live task all of whose realizations are partners in the sense of Section~\ref{payload}.
\end{lemma}
\begin{proof}
Run the preceding stabilization for successive marks. At any $\beta<i^{++}$ the preceding run has size at most $i^+$. Hence the frame at this step exists. No union over the full $i^{++}$ steps is required.

If the conclusion always fails, select a failing row $y_\beta$ at each step. Apply the strong matrix $M_i$ to their scalars and patterns. For some $\alpha<\beta$ the scalars agree, and the matrix agreement set is contained in $\alpha\times i^+$, has size at most $i$ and has identical pattern values. Write exactly those values into a task for $\alpha$, together with the common scalar. The row $y_\alpha$ realizes it at its stabilized frame. It is therefore live, also at the later frame for $\beta$. Every row satisfying this task matches $y_\beta$ on the entire agreement set. This contradicts the choice of $y_\beta$.
\end{proof}

\noindent The property in the lemma persists. Run the argument over the phases, freezing the earlier bands as in Section~\ref{layout}. It gives a single frame $F$ and a mark $m_i$ for every phase. The row which will use all those marks is chosen only after the live tasks have been allocated.
\trace{\code{ChooseMarks/OverlapNote}, \code{ChooseMarks/AptTask}, \src{ChooseMarks/DiagonalMark}{Report.all\_marks}.}

\clearpage
\section{Coordinating the slots and cutoffs}\label{arms}

List every live task at the common frame $F$. Assign those for phase $i$ to distinct indices $u$ in $[i^+,i^{++})$. These intervals are disjoint. For such a task and a site $d$,
\[
                     u<d\quad\Longleftrightarrow\quad i^+<d ,
\]
because $d$ is a cardinal. The range in which capture acts is therefore exactly the range in which the frame must be respected.
\trace{\code{TaskArms/LiveQueue}, \code{TaskArms/ArmBands}.}

\lead{The offer for $u$} Given thresholds $t$, extend $F$ as in Section~\ref{layout}, covering all cells with first coordinate at most $t_d$ at each active site. By liveness there is a row $b_u$ realizing the task and passing the enlarged frame. Offer the vector of its cutoffs, including $b_u$ at the root. The lower cutoffs are eligible by passing, and the entire covered region has paint $2$. At an unused index offer any eligible values.

Choose $g_d$ bounding the first coordinates committed by $F$ at each lower site. Such a bound exists below $d^+$ by injectivity of the slot assignment. Apply Lemma~\ref{captlemma}. We obtain the chosen rows $b_u$ for the used indices and lower cutoffs $H_d$ eligible over $g_d$. They satisfy
\[
                  L_d(h_d(b_u),H_d)\qquad (u<d<\eta).
\]
For $u<v<d$, every active cell of $b_u$ at $d$ has first coordinate below $h_d(b_u)\le t_{v,d}$. Thus it has paint $2$ in $b_v$. This argument also applies at the root.
\trace{\code{TaskArms/OfferTask}, \code{TaskArms/ActualOffers}, \src{TaskArms/SharedCells}{Gathered.priority}.}

\lead{One final row} At a fixed address at most one applicable $b_u$ can have paint different from $2$. List the addresses where it has paint $0$. There are at most $\eta$ of these, by counting the rows and their active domains. Choose a later occurrence $y$ of the description consisting of $F$, the chosen marks, cutoffs $H_d$ and this list. Choose it above all selected rows and all root commitments.

Outside $F$, its paint is $1$ where a relevant earlier row has paint $0$, and $0$ when that row has paint $1$. Hence equal paints on common active cells imply equal slots. At the lower active sites the cutoffs are adjacent. The final row passes $F$ in every phase. Set $i=\Lev(\ell_y)$, so $\ell_y<i^+$. Its chosen mark now supplies a live task, and the row $b=b_u<y$ realizing this task is a partner with precisely these alignment properties.
\trace{\code{Alignment/NewPaint}, \code{Alignment/LastRow}, \src{Alignment/AlignQueue}{Queue.obtain\_pair}, \src{ChooseMarks/PartnerPair}{Report.partners}.}

\clearpage
\section{The least common position}\label{endmatch}

\begin{prop}\label{finalrows}
Under the arithmetic, earlier matrices and capture property established at a singular limit, the rows and windows of Sections~\ref{route}--\ref{payload} win the row problem of Section~\ref{rows}.
\end{prop}
\begin{proof}
Use the pair $b<y$ and phase $i$ of Section~\ref{arms}. Their labels agree by equality of the scalars. For any $x\in D(b,y)$, equality of the entries gives equal root paints, hence equal root slots. The starting positions coincide and their recursive colours are equal.

Inside the model take the least position $z$ reached from $x$ in both rows with $P_b(z)=P_y(z)$. This is a minimum of a nonempty definable set. We claim $d=\Lev(z)\le i^+$. Suppose instead that $d>i^+$. The branch information of Section~\ref{payload} must coincide.
\begin{enumerate}
\item If both routes stop, both cutoffs are at most $z$. They are adjacent in $L_d$. Their colours in the same proper initial-segment colouring $c_z$ must differ.
\item If just one stops, the codes for stopping and moving have distinct first fields.
\item If both move, equal paints give identical slots by alignment. The next positions therefore coincide. The branch codes also give equal recursive colours at this strictly smaller position, contradicting minimality.
\end{enumerate}
Consequently $z<i^{++}$, so $x$ lies in the preassigned window $W_{b,i}$. If $d<i$, then $z<i$, and the scalar gives $R_b(z)=R_y(z)$. Otherwise $d=i$ or $i^+$. The common signal gives equal scores at $(z,0)$ in $M_i$. The partner property gives equality of the patterns there, hence again equality of $R_b(z)$ and $R_y(z)$. By unique origin these are the replies at $x$.

The position $z$ could depend on $x$. The phase $i$ was chosen before $x$, which proves the simultaneous assertion
\[
          \exists i<\eta\ \ \forall x\in D(b,y),\qquad
                 x\in W_{b,i}\ \land\ r_b(x)=r_y(x).
\]
\end{proof}
\trace{\code{PathInk/EqualBranches}, \src{LimitMatch/CommonEndpoint}{Artist.recover}, \src{LimitMatch/MatchRows}{match\_limit}.}

\lead{Closing the induction} Proposition~\ref{finalrows} supplies the missing rows in each limit extension. All stages now succeed, so the iteration gives the obstructions of Section~\ref{neg}. The quotient satisfies $\Z+\neg Q$. The product of Section~\ref{pos} gives a quotient satisfying $\Z+Q$. Soundness in the same calculus proves Theorem~\ref{main}.
\trace{\src{SingularSetting/ActualAxis}{apply\_matching}, \src{ScriptData/AllSteps}{stations}, \src{LimitMatch/ConZFC}{build\_stations}, \src{LimitMatch/ConZFC}{relative\_independence}.}

\clearpage
\section{Triangle-free hosts of the exact size}\label{strong}

The negative construction gives more than failure of a witness. Let $B$ denote the following assertion in the same model. For every cardinal $\mu>\A$ there is a graph $D$ such that
\begin{align*}
  V(D)&=\mu,\qquad \chi(D)=\mu,\qquad K_3\not\hookrightarrow D,\\
  H&\subseteq D,\quad \chi(H)\le \A
              \quad\Longrightarrow\quad \chi(H)\le\N .
\end{align*}
Here $H$ can have any subset of the vertices and any subset of the available edges. In particular no subgraph has chromatic number $\A$. The strict inequality on $\mu$ is necessary. At equality the host itself would violate the second line.

\lead{Triangle-freeness along projections} In the diagrams of Section~\ref{rows}, a triangle with $x<y<z$ would put $x,y\in T_z$ and give the edge $x\to y$. The spacing rule would imply $x<x$. In the generic graph the three edges can be read in one common diagram, since the entries at old vertices never change. This proves the property at the column step. The certificate retains this fact under projections, at two-step extensions and in the final quotient. The last transfer uses bounded absoluteness for this property, and stabilization for the assertions about colourings.
\trace{\src{Menus/GraphGoal}{Generic.triangle\_free}, \src{Stations/StableGap}{survives\_free}, \extsrc{FreeStage}{carry\_free}.}

\lead{Keeping the vertex ordinal} For each $\alpha<\mu$ choose a local obstruction defeating $\alpha$ as in Section~\ref{neg}. Pad to $\mu$ by isolated vertices. Only edges within the old domain are retained. A smaller colouring of the padded graph restricts to one of the old graph. Conversely a countable colouring on the old vertices extends by giving every isolated vertex the same colour. Both facts hold internally by separation.

Take the range of this choice of components. Its size is at most $\mu$, even if many indices choose the same graph. Index that range injectively in $\mu$ and use an internal injection $\mu\times\mu\to\mu$ to code a component number and a local vertex. On this vertex ordinal take just the edges within each component, leaving unused codes isolated. A triangle would be confined to a component. A colouring by $\alpha<\mu$ would colour the chosen obstruction for $\alpha$. Thus the chromatic number is exactly $\mu$.

For any $\omega_1$-colourable subgraph restrict to its parts in the components. Each part is triangle-free and admits a countable colouring by the gap property. Choose such colourings internally and reuse the palette throughout. This proves $B$ for all $\mu$ in one model.
\trace{\extsrc{Components}{dichotomy}, \extsrc{DisjointUnion}{exact\_free}, \extsrc{HighExamples}{high\_model}, \extsrc{Result}{triangle\_free\_counterexamples}.}

\clearpage
\section{Preserving CH by reading reals}\label{ch}

\begin{prop}
From $\con(\Z)$ one obtains countable membership structures satisfying $\Z+\CH+Q$ and $\Z+\CH+\neg Q$.
\end{prop}

\lead{Countable decisions} Write $\operatorname{Decide}(\omega)$ for the following property of a ground order. Given a definable family of dense requirements $(D_i:i\in\omega^M)$ and a condition $p$, find $q\le p$ such that for each $i$ there is an $r\in D_i$ with $q\le r$. All objects used to run the recursion, including its history, belong to the model. The negative iteration has this property by guided lower bounds and pasting. For the product, controlling only later coordinates would leave the first levels untreated.

\begin{lemma}
The entire product has $\operatorname{Decide}(\omega)$.
\end{lemma}
\begin{proof}
Every nonempty level $A$ contains each internal natural number. Indeed it contains the empty set by closure under subsets. If $n\in A$, then $n+1\subseteq\Pow(n)$, and the closure rules give $n+1\in A$. Apply the internal least-counterexample principle. We have used $\omega^M\subseteq A$, which is weaker than $\omega^M\in A$.

Use internal recursion to extend into the dense requirements. Take the union of the descending tables at limits. Values agree on overlaps. At level $A$ choose the least permitted enumeration of the records at each step. Every record in the union has an address consisting of its time and its local enumeration index. Both lie in $A$, so their ordered pair lies in $A$ by closure. Thus the records still admit a partial enumeration from $A$. An empty level carries no records at any step. The union gives the required lower bound.
\end{proof}
\trace{\extsrc{ProductClosure}{countable\_budget}, \extsrc{ProductClosure}{product\_decides}, \code{Construction/Decisions}.}

\lead{Reading subsets} For each name $\dot X$ add one dense requirement to the external run. It asks for a condition $q$ deciding $\check i\in\dot X$ simultaneously for every $i\in\omega^M$. The preceding property gives its density. Ground separation forms
\[
                 X_q=\{i\in\omega^M:q\forces\check i\in\dot X\}.
\]
If the value of $\dot X$ is a subset of the checked $\omega$, it equals the value of $\check X_q$. Every member of the checked ordinal is the image of a ground element, and compatible decisions agree. The ground enumeration of its subsets therefore still covers all reals. The original ordinal bound for the indices and the injections of smaller ordinals into $\omega$ survive. This gives CH, while the original graph requirements continue to hold.
\trace{\extsrc{NoNewReals}{name\_read}, \extsrc{BothCH}{carry\_bound}, \extsrc{CHResult}{independence\_ch}.}

\clearpage
\section{The power sets of the negative model}\label{gch}

The argument for CH uses one countable family of decisions per name. We do not assume that the entire iteration decides all membership questions at an arbitrary larger width. Instead we use the preservation theorem at a suitable prefix.

\begin{lemma}\label{cols}
For ordinals $a,b$, a bound $\card{\Pow(a)}\le\card b$ can be represented by a relation $R$ on $a\times b$ such that
\[
               \forall X\subseteq a\quad\exists j<b\quad
                   \forall x<a\quad(x\in X\ \longleftrightarrow\ R(x,j)).
\]
\end{lemma}
\begin{proof}
Given the bound, put each subset into the column indexed by its code. Conversely each subset has at least one index and no index serves two different subsets. These disjoint lists of indices give an injection. Both conversions use only sets in the structure.
\end{proof}
\trace{\extsrc{SubsetTables}{table\_of\_ceiling}, \extsrc{SubsetTables}{ceiling\_of\_table}.}

\begin{center}
\includegraphics[width=.97\linewidth]{figures/transfer.pdf}
\end{center}

\lead{From a later stage to a prefix} Let $a$ be an infinite initial ordinal in the final model. It is represented by a ground ordinal, initial there as well. Let $b$ be its ground successor cardinal. Consider the prefix before the station of width $a$. Its certificate preserves the relevant cardinal data and gives the power-set bound at $(a,b)$. From that point onward decisions about relations on $a\times a$ can be read in the prefix. This is the same control of later names used in the persistence of the local graph gaps.

Given a subset $X$ at a later stage, form the binary relation
\[
                       D_X(x,y)\quad\longleftrightarrow\quad x\in X\qquad(x,y<a).
\]
Reading it back and applying separation to $D_X(x,x)$ produces a prefix subset with exactly the same membership on checked indices. The prefix bound assigns it a column in a table as in Lemma~\ref{cols}. In the forward direction this whole $a\times b$ table has a name at any sufficiently rich later stage. The column covers $X$. Thus arbitrarily late layers satisfy the required test.
\trace{\code{Stations/NoLaterTables}, \code{Stations/ReadEarly}, \extsrc{PrefixPower}{later\_ceiling}.}

\lead{From the layers to the union} Take a layer containing all subsets of $a$ in the final model, and a later one passing the test. Its enumeration covers all those subsets in the union. Every ordinal below the checked $b$ still injects into $a$, witnessed by a ground injection. These facts give the GCH bound. Both this argument and the graph obstructions use the same station histories and the same quotient. In particular $\con(\Z)$ implies $\con(\Z+\GCH+B)$.
\trace{\extsrc{UnionPower}{in\_union}, \extsrc{UnionPower}{gch\_of\_tests}, \extsrc{HighExamples}{high\_model}.}

\clearpage
\section{Two implications inside the proof system}\label{object}

The high-chromatic obstruction $B$ has its own closed first-order sentence. Its leading ordinal variables designate $\omega$ and the first uncountable cardinal. In the graph clause the vertex ordinal and the chromatic number are the same variable $\mu$. The subgraph clause quantifies over a subset of $\mu$ and a separate edge relation. It allows all edge deletions. In an arbitrary membership structure the sentence is equivalent to the internal assertion of Section~\ref{strong}.
\trace{\extsrc{HighSentence}{high\_closed}, \extsrc{HighSentence}{high\_read}, \extsrc{ContinuumSyntax}{gch\_read}.}

\lead{The earlier draft} The sentence $R$ in the \hf{paper/relative.pdf}{technical draft} requires that every candidate host cardinal fail at $\A$. For each $\mu>\A$ it also requires a triangle-free host of size and chromatic number $\mu$ with no subgraph of chromatic number $\A$. For a subgraph admitting $\A$ colours, failure of countable colourability forces chromatic number exactly $\A$, since every smaller ordinal injects into $\omega$. Together with the cases at and below $\A$ in Section~\ref{neg}, this gives $\Z\vdash B\leftrightarrow R$.
\trace{\extsrc{Draft}{draft\_read}, \extsrc{Result}{high\_iff\_draftR}, \extsrc{Result}{relative\_draft}.}

\begin{theorem}\label{inside}
There are Hilbert derivations
\[
                      \Z\vdash B\to\neg Q,\qquad
                      \Z\vdash\GCH\to\CH .
\]
Assuming $\con(\Z)$, each of $Q$ and $B$ is independent over $\Z$ and over $\Z+\CH$. Moreover $\Z+\GCH+B$, $\Z+\GCH+R$ and $\Z+\GCH+\neg Q$ are each equiconsistent with $\Z$.
\end{theorem}
\begin{proof}
In every countable ZFC structure, $B$ deals with proposed witnesses above $\A$. Complete graphs and the diagonal tree from Section~\ref{neg} deal with the remaining proposals. The second implication specializes the power-set bound to the first infinite cardinal.

For the syntactic step, suppose the calculus fails to prove an implication $\varphi$ just established in all countable structures. Then $\neg\varphi$ is a consistent requirement by double-negation elimination. Run the Henkin construction with that requirement as its starting condition. The truth lemma gives a countable model in which the implication fails, a contradiction. This establishes both derivability claims without a consistency assumption.

With $\con(\Z)$ as premise, the negative construction gives a model of $\Z+\GCH+B$, hence also of $\CH+\neg Q$. The positive construction gives a model of $\Z+\CH+Q$, hence of $\neg B$. Soundness and restriction of the theories prove the claims.
\end{proof}
\trace{\src{Relative/Henkin}{provable\_of\_models}, \extsrc{Result}{high\_implies\_negative}, \extsrc{Result}{high\_independent}.}

\begin{center}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lll@{}}
\toprule
\textbf{Theory} & \textbf{Consistent extensions obtained} & \textbf{Consequence}\\
\midrule
$\Z$ & $Q,\ \neg Q,\ B,\ \neg B$ & Both independent\\
$\Z+\CH$ & $Q,\ \neg Q,\ B,\ \neg B$ & Both independent\\
$\Z+\GCH$ & $B$ together with $\neg Q$ & Cannot prove $Q$\\
\bottomrule
\end{tabular}
\end{center}
\noindent Each entry is relative to $\con(\Z)$. In the first two rows the four extensions are considered separately. The positive consistency question with GCH is outside these results.

\clearpage
\section{The formal result and its checks}\label{audit}

\lead{Entry points} The repository at \href{\repo/tree/\rev}{revision \txt{ebc611d}} contains the full proof. Source links here point to that revision. The public namespace is \txt{E1175Rel}. \hf{VerifyRelative.lean}{VerifyRelative.lean} checks the type of Theorem~\ref{main} and confirms that the two intermediate propositions have proofs without hypotheses.

\begin{center}
\renewcommand{\arraystretch}{1.23}
\begin{tabular}{@{}p{.46\linewidth}p{.47\linewidth}@{}}
\toprule
\textbf{Lean declaration} & \textbf{Type or consequence}\\
\midrule
\src{Thinning/FinishRows}{Internal1175.solved\_rows} & \txt{Internal1175.Simultaneous}\\
\src{LimitMatch/ConZFC}{Internal1175.build\_stations} & \txt{Iter.BuildStations}\\
\hf{Erdos1175Rel.lean}{erdos\_1175} & Both relative consistencies and both nonderivability results\\
\src{LimitMatch/ConZFC}{Internal1175.equiconsistency} & Each extension is equiconsistent with ZFC\\
\hf{Erdos1175/GraphReading.lean}{graph\_reading} & Interpretation as a statement about Lean simple graphs\\
\extsrc{Result}{models\_ch\_gch} & Countable models with explicit counterexamples at $\A$\\
\extsrc{Result}{erdos\_1175\_ch} & Both signs with CH and the negative sign with GCH\\
\extsrc{Result}{triangle\_free\_counterexamples} & Exact hosts on each $\mu>\A$\\
\extsrc{Result}{high\_equiconsistent} & $\con(\Z)\leftrightarrow\con(\Z+\GCH+B)$\\
\bottomrule
\end{tabular}
\end{center}

\lead{Checks performed} The local build used Lean 4.37.0-rc1, pinned dependencies and a fresh project build directory. The core has 624 modules including its entry point. We checked the expanded theorem types and ran a \hf{verification/relative-ch/fresh.txt}{fresh kernel replay} of the strengthened module with all its imports. The \hf{VerifyRelativeCHMeaning.lean}{comparison program} checks the CH and GCH sentences against~\cite{comp} by definitional equality.

The \hf{verification/relative/core.json}{core export}, \hf{verification/relative/meaning.json}{graph export} and \hf{verification/relative-ch/replay.json}{strengthened results} were each accepted by the six checker configurations in a local sandboxed replay. All three axiom reports list only \txt{propext}, \txt{Classical.choice} and \txt{Quot.sound}. A hypothesis is visible in the theorem type and requires separate inspection. See the \hf{verification/relative/README.md}{base guide} and \hf{verification/relative-ch/README.md}{additional checks} for commands, inventories and reports.

\lead{Scope} The relative results are Lean metatheorems about a first-order proof system. They take $\con(\Z)$ as input. They neither prove that premise within $\Z$ nor interpret Lean's foundations in $\Z$. The countable witnesses may be externally ill-founded. The transitive-model construction in~\cite{comp}, with a height supplied by the ambient universes, is absent from these proofs.

\lead{Credit} The starting points are DotCSV's positive argument, Mascort's negative programme and elcontemplador's regular-width work. OpenAI Codex produced the adaptations, Lean implementation and exposition under the repository owner's direction.
\clearpage
\markright{REFERENCES}
\vspace{2mm}
\noindent{\color{line}\rule{\textwidth}{.55pt}}\par
\noindent{\sffamily\footnotesize\color{steel}FORMAL PROOF\quad\href{\repo/tree/\rev}{\txt{\rev}}}\par
\smallskip
\noindent\small The \hf{docs/credits.md}{source notes} give further background and licensing information. The \hf{verification/relative/SHA256SUMS}{base inventory} and \hf{verification/relative-ch/SHA256SUMS}{additional inventory} fix the proof files and the recorded checks.
\end{document}